\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Three-subspace interpolation for $q$-matroids}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Three-Subspace Interpolation for q-Matroids},
  pdfkeywords={q-matroids, rank interpolation, representability, linear rank inequalities}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\usepackage{upquote}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\rk}{\operatorname{rank}}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Three-Subspace Interpolation for $q$-Matroids}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Can one linear map preserve three prescribed ranks of a $q$-matroid
without decreasing any other rank or changing the total rank?
We allow finite extensions of the ground field and give a formula
for the minimum sum of the three rank increases. It is the maximum
of zero and $q-2$ expressions obtained by varying a scalar in a
linear relation among the three subspaces. Every nonnegative
integer allocation of this minimum is attainable, with simultaneous
equality on the pairwise sums, the total sum and the common intersection.
Over $\F_2$ every triple admits exact interpolation, although four
subspaces can already be incompatible. For $q>2$, deciding exact
interpolation requires exactly $q+3$ deterministic rank queries in
the worst case. We also reduce the maximum over triples to
complementary subspaces in quotient spaces. In dimension $n$ and rank
$r$, for $q>2$ this maximum can take every integer value from zero to
$\lfloor\min(r,n-r)/2\rfloor$ and no others.
\end{abstract}


\section{Three prescribed ranks}

Suppose that three planes in a four-dimensional space each have
rank one, while each pair spans a space of rank two. Can we map
the planes to three lines and keep every independent plane
independent? For the coordinate planes and the diagonal in $W\oplus W$ with $\dim W=2$,
there is an immediate restriction. The three image lines must
be distinct since each pair spans a space containing an independent plane. Choose output coordinates making them the axes and
the diagonal. The map then has the form
$(x,y)\mapsto(\ell(x),\ell(y))$ since the two coordinate
functionals agree on the diagonal. Hence every graph
$\{(x,\lambda x):x\in W\}$ also maps into a line. A single
independent graph rules out the desired map.

This example suggests two questions. What replaces the scalar
graphs when the three subspaces intersect or have different
dimensions? If exact agreement fails, which of the three ranks
must increase, and by how much? We answer both questions for
arbitrary rank.

\subsection{The fixed-triple formula}
Let $F=\F_q$, let $V$ have dimension $n$ over $F$, and write
$M=(V,\rho)$ for a $q$-matroid of rank $r$. Thus $\rho$ is an
integer-valued function on the subspaces of $V$, with
$0\le\rho(X)\le\dim X$, monotone under inclusion, satisfying
\[
 \rho(X+Y)+\rho(X\cap Y)\le\rho(X)+\rho(Y),\qquad \rho(V)=r .
\]
For $K/F$ a finite extension put $X_K=K\otimes_F X$. A subspace $X$ is independent if $\rho(X)=\dim X$. We call a
surjective $K$-linear map $G:V_K\to K^r$ a \emph{witness} if
\[
 h_G(X)=\dim_K G(X_K)\ \ge\ \rho(X)\qquad(X\le V).
\]
Its error is $\eps_G(X)=h_G(X)-\rho(X)$. We call $G$ exact
on $X$ when this error vanishes. All the
original independence constraints remain in force even if we
request equality at only a few subspaces. Equivalently the identity
from $(V,h_G)$ to $M$ is a weak map \cite{glj}, with both ranks
equal to $r$ on $V$.

We minimize over maps and finite extensions. The map may depend on
the triple. A single sufficiently large extension works for all triples.

Fix an ordered triple $\mathcal A=(A_1,A_2,A_3)$, allowing repetitions.
Write $S=A_1+A_2+A_3$, $T=A_1\cap A_2\cap A_3$ and
$\Lambda=F\setminus\{0,1\}$. For each $\lambda\in\Lambda$ form
the subspace
\begin{equation}\label{eq:H}
 H_\lambda=\{x+\lambda y:x\in A_1,\ y\in A_2,\ x+y\in A_3\}.
\end{equation}
It is computed by solving linear equations over $F$. Define
\begin{equation}\label{eq:g}
 g_M(\mathcal A)=\max\left(\{0\}\cup
 \left\{\rho(S)+\rho(T)+\rho(H_\lambda)
       -\sum_{i=1}^3\rho(A_i):\lambda\in\Lambda\right\}\right).
\end{equation}

\begin{theorem}[Three-subspace interpolation]\label{thm:fixed}
For every $q$-matroid $M$, every triple $\mathcal A$ and
all nonnegative integers $b_1,b_2,b_3$,
there is a witness satisfying $\eps_G(A_i)\le b_i$ for $i=1,2,3$
if and only if
\begin{equation}\label{eq:budget}
                        b_1+b_2+b_3\ \ge\ g_M(\mathcal A).
\end{equation}
Every nonnegative integer vector with sum $g_M(\mathcal A)$ occurs
as the error vector of a witness which is also exact on $S$, $T$
and the three pairwise sums $A_i+A_j$.

Let $B(M)$ count the $r$-dimensional subspaces of rank $r$ in $M$.
For the existence assertions any extension $K/F$ with
$|K|>2B(M)$ suffices.
\end{theorem}

Call $g_M(\mathcal A)$ the \emph{defect} of the triple.
A rank query chooses any $X\le V$ and returns $\rho(X)$. Formula~\eqref{eq:g}
uses at most $3+2+(q-2)=q+3$ queries. For $q>2$ this is sharp even for deciding whether
zero error is possible (Theorem~\ref{thm:query}). Constructing a witness can take
many more operations. In particular the field bound depends on the
number of bases. The conclusion gives
\begin{equation}\label{eq:objectives}
 \min_G\sum_i\eps_G(A_i)=g_M(\mathcal A),\qquad
 \min_G\max_i\eps_G(A_i)=\left\lceil g_M(\mathcal A)/3\right\rceil .
\end{equation}
Indeed one may distribute the minimum as evenly as possible, or
put all of it on one test. If $q=2$, the set $\Lambda$ is empty.
For any $q$, repeating a test gives $g_M=0$ since then
$H_\lambda$ equals the repeated space and submodularity applies.
In particular any two tests can be matched exactly.

\paragraph{The opening example.}
Take $A_1=W\oplus0$, $A_2=0\oplus W$, $A_3=\{(x,x):x\in W\}$
with $\dim W=2$, $r=2$ and $\rho(A_i)=1$. Then
$H_\lambda=\{(x,\lambda x):x\in W\}$. Each term in \eqref{eq:g}
besides zero is $\rho(H_\lambda)-1$. Over $\F_3$ it suffices to
check the single plane $H_2$. If it is independent, any one of
the three ranks can be increased to two while keeping the other
two at one. If it is dependent, all three can be kept at one.

\subsection{The lower bound}
The following inequality explains the appearance of \eqref{eq:H}.
It holds for an arbitrary linear map, even without domination.
\begin{lemma}\label{lem:lower}
For every $K$-linear map $G$ on $V_K$ and every $\lambda\in\Lambda$,
\[
  h_G(S)+h_G(T)+h_G(H_\lambda)\le \sum_i h_G(A_i).
\]
\end{lemma}
\begin{proof}
Set $U_i=G((A_i)_K)$. The space of pairs $(u,v)\in U_1\oplus U_2$
such that $u+v\in U_3$ has dimension $\sum_i\dim U_i-h_G(S)$,
by mapping to $(U_1+U_2+U_3)/U_3$. On this space the map
$(u,v)\mapsto u+\lambda v$ has kernel
$\{(-\lambda v,v):v\in U_1\cap U_2\cap U_3\}$ since
$\lambda\ne0,1$. Its kernel has dimension at least $h_G(T)$ and
its image contains $G((H_\lambda)_K)$.
\end{proof}

Write $d_\lambda$ for the signed expression in \eqref{eq:g}.
For any witness the lemma gives
\[
 \sum_i\eps_G(A_i)-d_\lambda
 \ \ge\ \eps_G(S)+\eps_G(T)+\eps_G(H_\lambda)\ \ge\ 0 .
\]
This proves necessity in Theorem~\ref{thm:fixed}. It also shows
that if $d_\lambda=g_M(\mathcal A)$, \emph{every} witness attaining
this bound is exact on $S,T,H_\lambda$. This applies
simultaneously to all such $\lambda$, even for a tie at zero.

For sufficiency we must keep \emph{all}
independent subspaces independent while allowing every optimal
distribution of errors. A pair of output rows will map the tests
to the two axes and the diagonal. Each unit of necessary error
will replace one such pair by two independently chosen rows.
We implement this construction in Sections~\ref{sec:paired}--\ref{sec:build}.

\subsection{Context and consequences}
We use the rank axioms of Jurrius and Pellikaan \cite{jp}.
For ordinary matroids, any four subsets admit simultaneous
rank interpolation over any infinite field \cite{li1}. The coordinate lifts in \cite{li2} preserve
prescribed patterns on coordinate subspaces. Arbitrary subspaces
need not be coordinate subspaces for any common basis. The two
axes and the diagonal already illustrate this distinction.

The binary four-plane obstruction is due to Ceria and Jurrius
\cite[Theorem~19 and Corollary~20]{cj}. Qiu, Smaldore, Wang,
Zanella and Zullo
\cite[Theorem~9.6 and Corollary~9.7]{qiu} obtained restrictions
on rank-two representability from partial spreads and reguli.
In particular their Theorem~9.6 excludes the three-plane
rank-two example of Section~\ref{sec:extreme} for $q>2$.
Both obstructions concern representation of the full rank
function. Theorem~\ref{thm:fixed} treats a prescribed triple
in any rank. It constructs a dominating representable rank
for every optimal allocation, even if $M$ itself has no
representation.

Section~\ref{sec:interval} reduces the worst triple to a family
of intervals, giving a rank-table criterion for exact agreement
on every triple. Section~\ref{sec:extreme} determines all possible
worst errors and the least number of tests that can force failure
at fixed rank and dimension. Section~\ref{sec:block} treats rational
budgets for normalized block maps and compares the obstruction
with inequalities on ranks of sums.

\section{The rank of a repeated projection}\label{sec:paired}

For an $F$-space $W$ and $s=[u:v]\in\PP^1(F)$,
write $L_s(W)=\{(uw,vw):w\in W\}$. The labels $0,\infty,1,\lambda$
mean $[1:0],[0:1],[1:1],[1:\lambda]$. Write $L_s$ when $W$ is clear.
We need to project two coordinates by the \emph{same} matrix.
If $X$ is the graph of an invertible operator, full row rank asks
for a $k$-dimensional space of covectors disjoint from its image under the dual
operator, an instance of the anti-invariant subspace problem
\cite{kn}. We use the following formula for arbitrary $X$.

\begin{lemma}[Paired projection]\label{lem:paired}
Let $W$ be finite-dimensional over any field $F$.
For $X\le W\oplus W$ of dimension $a$ put
$\sigma=\max_{s\in\PP^1(F)}\dim(X\cap L_s)$. For each integer $k\ge0$,
\begin{equation}\label{eq:paired}
 \max_{P:W\to F^k}\rk\big((P\oplus P)|_X\big)
                   =\min\{a,2k,k+a-\sigma\}.
\end{equation}
\end{lemma}
\begin{proof}
Every slope has image dimension at most $k$, giving the third
upper bound. First assume $a\ge2k$ and $\sigma\le a-k$. We prove
that rank $2k$ is attainable by induction on $k$, starting with
$k=0$. For $k>0$ we seek a functional $\ell\in W^*$ such that
\[
 T_\ell:X\longrightarrow F^2,\qquad (x,y)\longmapsto(\ell x,\ell y)
\]
has rank two and is nonzero on every slope intersection of dimension
$a-k$. The kernel in $X$ will then have dimension $a-2$ with
all slope intersections of dimension at most $a-k-1$.
This permits the next $k-1$ rows by induction.

If a slope attains $a-k$, move it to the first axis by an invertible
scalar change of the two coordinates. Such a change commutes with
applying the same functional twice. Put
$U=\{x:(x,0)\in X\}$ and let $Z$ be the second projection of $X$.
Then $\dim U=a-k$ and $\dim Z=k$. Choose $\ell$ nonzero on both
spaces, since two proper subspaces cannot cover $W^*$. The two
coordinates now give rank two. Every other intersection of dimension
$a-k$ projects injectively to $Z$, hence onto $Z$ since $a-k\ge k$.
Thus $\ell$ works there as well.

If no slope attains $a-k$, only rank two is required. Suppose all
$T_\ell$ have rank at most one. Fix a nonzero member $u\otimes f$,
where $u\in F^2$ and $f\in X^*$. Any other nonzero member
$v\otimes g$ has either $v\in Fu$ or $g\in Ff$, since otherwise
their sum has rank two. Members satisfying only opposite alternatives
would also have sum of rank two. Consequently all images lie in
$Fu$, or every member kills $\ker f$. The first forces $X$ into a
single slope, and the second contradicts $\bigcap_\ell\ker T_\ell=0$
as $a\ge2$. This finishes the induction.

In general use $k_0=\min\{k,\lfloor a/2\rfloor,a-\sigma\}$ rows
to obtain rank $2k_0$. Each further row can increase rank by at
least one until the kernel vanishes, by detecting a nonzero
coordinate of a remaining vector. The resulting lower bound
$\min(a,k+k_0)$ equals the right side of \eqref{eq:paired} since
the term $k+\lfloor a/2\rfloor$ is at least $\min(a,2k)$.
\end{proof}

In particular a minor of the order in \eqref{eq:paired} is a
nonzero polynomial over the original field. We will apply this fact
to several subspaces at once, using a separate minor for each.

\section{Rows with prescribed restrictions}\label{sec:hall}

The construction uses the one- and two-dimensional blocks familiar
from the classical three-subspace problem \cite{br}. We construct
the rows explicitly, so we need no classification of triples.
Throughout, $\{i,j,l\}=\{1,2,3\}$ when the three indices are
distinct. Put
\[
 P_i=A_j+A_l,\quad B_i=A_j\cap A_l,\quad
 D=B_1+B_2+B_3,\quad E=P_1\cap P_2\cap P_3.
\]
We have $D\le E$. Label the three designated slopes by
$s_1=0$, $s_2=\infty$, $s_3=1$.

\subsection{Which directions are forced?}
A permitted pair of rows belongs to
\[
 \cH=\{(f,h)\in V^*\oplus V^*: h|_{A_1}=0,\ f|_{A_2}=0,\
                                  (f-h)|_{A_3}=0\}.
\]
Thus the image of $A_i$ in a row pair lies in $L_{s_i}(F)$.
Let $T_s$ consist of vectors $z$ for which \emph{every} permitted
pair maps $z$ into $L_s(F)$.

\begin{lemma}\label{lem:forced}
The common kernel of all pairs is $D$, and
\begin{equation}\label{eq:forced}
 T_{s_i}=A_i+B_i=A_i+D,\qquad
 T_\lambda=H_\lambda\quad(\lambda\in\Lambda).
\end{equation}
In particular $H_\lambda\le E$.
\end{lemma}
\begin{proof}
Using the natural pairing, the annihilator of $\cH$ is
\[
 \cH^\circ=\{(b+c,a-c):a\in A_1,\ b\in A_2,\ c\in A_3\}.
\]
For finite $\lambda$, $z\in T_\lambda$ means
$(-\lambda z,z)\in\cH^\circ$. For $\lambda=0,1$ this gives
$A_1+B_1$ and $A_3+B_3$, respectively. The vertical case uses
$(z,0)$ and gives $A_2+B_2$. For $\lambda\ne0,1$, the equations
are equivalent to
\[
 z=(a+b)/(1-\lambda),\qquad \lambda a+b\in A_3 .
\]
Putting $x=a/(1-\lambda)$ and $y=b/(\lambda(1-\lambda))$
gives \eqref{eq:H} in both directions. Each of $x,y,x+y$ in
\eqref{eq:H} lies in $E$.

The common kernel is $T_0\cap T_\infty$. This contains $D$.
If $z=a_1+b_1=a_2+b_2$ with $a_i\in A_i$, $b_i\in B_i$,
then $z-b_1-b_2$ belongs to $A_1\cap A_2$. Thus $z\in D$.
\end{proof}

\subsection{A criterion for a specified list of rows}
The construction separates two tasks. First allocate rows that
limit the ranks of the tests. Then choose their coefficients so
that every basis of $M$ keeps full rank.

Take $k$ permitted pairs and $n_J$ scalar rows of type $J$
for each $J\subseteq[3]=\{1,2,3\}$. A row of type $J$ is any
functional vanishing on
\[
 C_J=\sum_{i\notin J}A_i .
\]
A row of type $\varnothing$ vanishes on $S$, and one of type
$[3]$ is unrestricted. Assume $2k+\sum_J n_J=r$, with all
multiplicities nonnegative integers. A \emph{downset} $\cI$
contains every subset of each of its members. Define
\[
 C(\cI)=\bigcap_{J\in\cI}C_J,\qquad
 N(\cI)=\sum_{J\in\cI}n_J,\qquad C(\varnothing)=V.
\]

\begin{proposition}\label{prop:rows}
A witness with these row restrictions exists over any extension of
size greater than $2B(M)$ if and only if for every downset $\cI$,
writing $C=C(\cI)$ and $N=N(\cI)$, we have
\begin{equation}\label{eq:rows}
 \begin{aligned}
 \rho(C)&\le r-N,\\
 \rho(C\cap D)&\le r-N-2k,\\
 \rho(C\cap T_s)&\le r-N-k &&(s\in\PP^1(F)).
 \end{aligned}
\end{equation}
These bounds are necessary over every extension.
\end{proposition}
\begin{proof}
The $N$ rows vanish on $C$. On $D$ the paired rows vanish,
and on $T_s$ they have rank at most $k$. Since the equations
defining the row spaces are over $F$, these restrictions persist
under extension. This proves necessity.

For sufficiency, recall that any $X\le V$ contains an independent
subspace of dimension $\rho(X)$, and any independent subspace
extends to a basis of $M$. Indeed if the current rank is too small,
some line in the desired ambient space raises it, since otherwise
submodularity would preclude any increase on their sum. Adding a
line increases rank by at most one. These facts also imply that all
subspaces of an independent subspace are independent. Hence it
suffices to be injective on every scalar-extended basis of $M$.

\paragraph{Choose the pairs.}
Fix one basis $X$. For this step work over an algebraic closure,
extending all linear spaces when necessary. A basis of $\cH$ over
$F$, of size $m$, gives the evaluation map
$J_0:V\to F^m\oplus F^m$ by listing the first and second rows
separately. Its kernel is $D$ and $J_0^{-1}(L_s)=T_s$. Choosing
$k$ row pairs amounts to applying $(P\oplus P)J_0$ with $P$ a
$k$ by $m$ matrix. For $Z=X\cap C$, Lemma~\ref{lem:paired}
applied to $J_0 Z$ gives a minimum kernel dimension on $Z$ equal to
\begin{equation}\label{eq:kernel}
 \max\left\{\dim Z-2k,\ \dim(Z\cap D),\
                  \max_{s\in\PP^1(F)}\dim(Z\cap T_s)-k\right\}.
\end{equation}
Indeed $\dim(J_0 Z\cap L_s)=\dim(Z\cap T_s)-\dim(Z\cap D)$.
The lemma is first applied over $F$. Scalar extension preserves
the upper bounds from the $F$-slopes as well as a nonzero
minor attaining the optimum. Thus the minimum is unchanged,
even though more slopes are available over the larger field.
The minima are attained simultaneously for all the finitely many
$C$ over the algebraic closure, by taking the product of the
nonzero minors from the lemma. Since $X$ is independent,
$\dim(X\cap U)\le\rho(U)$ for every ground subspace $U$.
Taking $U=C,C\cap D,C\cap T_s$ in turn, \eqref{eq:rows}
bounds each term of \eqref{eq:kernel} by $r-N-2k$.
For $\cI=\varnothing$ this gives rank $2k$ on $X$.
Denote the residual kernel there by $Y$, of dimension $r-2k$.

\paragraph{Complete the rows.}
The sum of the allowed scalar row spaces for types in $\cI$,
restricted to $Y$, has dimension
\[
             \dim Y-\dim(Y\cap C)\ \ge\ N.
\]
Here we used that the sum of annihilators is the annihilator of
the intersection. For an arbitrary collection of rows take the
downward closure of its types. This leaves the intersection $C$
unchanged, since $J'\subseteq J$ implies $C_{J'}\supseteq C_J$,
and its $N$ is at least the number of selected rows. Thus all
independent-representative inequalities hold. Choose a finite basis
of each allowed space of restrictions. For any set of row indices,
the union of the corresponding bases spans the sum of those spaces.
Rado's theorem \cite{rado} therefore gives independent restrictions
on $Y$, which we lift to allowed scalar rows.
Together with the pairs this gives injectivity on $X$.

\paragraph{Preserve all bases.}
The determinant on each basis is therefore a nonzero polynomial
on the same parameter space over $F$. Each scalar parameter occurs
in one row, and each entry of $P$ in at most two. The product over
all bases has degree at most $2B(M)$ in each variable. A nonzero
polynomial whose individual degrees are smaller than $|K|$ is
nonzero somewhere on the corresponding grid over $K$, by induction
using the univariate root bound. The resulting single map preserves
all bases, proving sufficiency.
\end{proof}

\section{An optimal allocation of the three errors}\label{sec:build}

We now choose the row counts in Proposition~\ref{prop:rows}.
Each scalar row can be used by one, two or all three tests, or by
none. One pair uses two output coordinates but contributes at most
one dimension to each test. We first count how many such pairs
would be needed for zero error. An extra slope of high rank can
force us to replace some pairs by scalar rows.

\subsection{Parameters and bounds}
Put $a_i=\rho(A_i)$, $R_i=\rho(P_i)$, $R=\rho(S)$, $c=\rho(T)$ and
$a=a_1+a_2+a_3$. Use the quantities
\begin{equation}\label{eq:par}
 \begin{aligned}
 v_i&=R-R_i, & p_i&=a_j+a_l-R_i,\\
 Q&=R_1+R_2+R_3-2R, & L&=a-R-c,\\
 t_0&=a-R_1-R_2-R_3+R, & t&=\max(c,t_0),\\
 k_0&=t-t_0, & d&=t+\sum_i(p_i-t).
 \end{aligned}
\end{equation}
The count $v_i$ reserves rows exclusively for $A_i$. If all
tests and pairwise sums were exact, $p_i$ would be the dimension
of the intersection of the other two images. We reserve $t$ rows
shared by the three tests and $p_i-t$ rows shared by the two
other than $i$. The remaining $k_0$ pairs would account for the
diagonal blocks. To see that the counts are feasible at the level
of dimensions, submodularity gives
\[
 p_i\ge\rho(B_i)\ge c,\qquad
 p_i-t_0=R_j+R_l-a_i-R\ge0 ,
\]
the latter since $P_j+P_l=S$ and $P_j\cap P_l\supseteq A_i$.
In particular $p_i\ge t$. Direct substitution yields
\begin{equation}\label{eq:identities}
 Q=R-\sum_i v_i,\quad k_0=\max(0,Q-L),\quad
 d=Q-2k_0,\quad d+k_0=\min(Q,L),\quad
 a_i=v_i+p_j+p_l-t+k_0 .
\end{equation}

\begin{lemma}\label{lem:bds}
For the subspaces of the triple we have
\begin{align}
 \rho\left(S\cap\bigcap_{i\in Z}P_i\right)&\le R-\sum_{i\in Z}v_i
                   &&(Z\subseteq[3]),\label{eq:Ps}\\
 \rho(D)&\le d,\qquad
 \rho(A_i\cap D)\le a_i-v_i-k_0,\label{eq:Ds}\\
 \rho(T_{s_i})&\le d+k_0+v_i,\qquad
 \rho(T_{s_i}\cap P_i)\le d+k_0.\label{eq:Ts}
\end{align}
\end{lemma}
\begin{proof}
When intersecting with $P_i$ in \eqref{eq:Ps}, the preceding
intersection contains $A_i$, so its sum with $P_i$ is $S$.
The rank therefore decreases by at least $v_i$. In particular
$\rho(E)\le Q$. Applying submodularity directly to $A_i$ and $P_i$
also gives $\rho(A_i\cap P_i)\le a_i-v_i$ since $A_i+P_i=S$.

If $t=t_0$, then $k_0=0$ and $d=Q$. Use $D\le E$ and
$D\le P_i$ for \eqref{eq:Ds}. Otherwise $t=c$. Each $B_i$
contains $T$, so $\rho(D)\le\sum_i p_i-2c=d$. Also
$A_i\cap D=B_j+B_l$ since $A_i\cap B_i=T$.
Its rank is at most $p_j+p_l-c=a_i-v_i-k_0$.

By Lemma~\ref{lem:forced}, $T_{s_i}=A_i+B_i$ has rank at most
$a_i+p_i-c=L+v_i$. It lies in $P_j\cap P_l$, giving also the
bound $Q+v_i$ by \eqref{eq:Ps}. Taking the smaller yields the
first estimate in \eqref{eq:Ts}. Since $T_{s_i}+P_i=S$,
intersection with $P_i$ saves at least $v_i$.
\end{proof}

\subsection{Choosing the rows}
Write $g=g_M(\mathcal A)$. For every additional slope,
$\rho(H_\lambda)\le\rho(E)\le Q$. Since the signed expression
in \eqref{eq:g} is $\rho(H_\lambda)-L$, it follows that
\begin{equation}\label{eq:cost}
 0\le g\le k_0,\qquad
 \rho(H_\lambda)\le\min(Q,L)+g=d+k_0+g\quad(\lambda\in\Lambda).
\end{equation}
Choose any nonnegative integers $u_1,u_2,u_3$ with sum $g$. Use
the following multiplicities.
\begin{equation}\label{eq:list}
 \begin{aligned}
 k&=k_0-g, & n_\varnothing&=r-R, & n_{\{i\}}&=v_i,\\
 n_{\{j,l\}}&=p_i-t+g-u_i, & n_{[3]}&=t .
 \end{aligned}
\end{equation}
Each unit of error on $A_i$ replaces one pair of rows by two
scalar rows, one for each two-element type containing $i$.
All counts are nonnegative. Equations \eqref{eq:identities} give
\begin{equation}\label{eq:caps}
 2k+\sum_J n_J=r,\qquad k+\sum_{J\ni i}n_J=a_i+u_i.
\end{equation}
On $A_i$ each pair has rank at most one. Thus the second count
bounds the rank there. The rows of type $\varnothing$ vanish on
$S$, and these together with type $\{i\}$ vanish on $P_i$.
Consequently any witness with these rows is exact on $S$ and
each $P_i$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:fixed}]
We check the twenty downsets in \eqref{eq:rows}. Write $C=C(\cI)$ and $b=r-N(\cI)$.
The three required upper bounds are $b$, $b-2k$ and $b-k$,
respectively. Group the downsets by their two-element members.
There are nine with none, six with one, three with two and two
with all three.

\paragraph{No two-element member.}
For nonempty $\cI$, let $Z=\{i:\{i\}\in\cI\}$. Then
\[
 C=S\cap\bigcap_{i\in Z}P_i,\qquad b=R-\sum_{i\in Z}v_i
                              =Q+\sum_{i\notin Z}v_i .
\]
The first bound follows from \eqref{eq:Ps}. The second holds since
$\rho(D)\le d=Q-2k_0$. For the designated slopes use
\eqref{eq:Ts}, taking the stronger bound when $i\in Z$.
For additional slopes use \eqref{eq:cost} and
$d+k_0+g=Q-k$. These give the third bound. For the empty downset
the first bound is $\rho(V)\le r$, and the other two follow from
the case $\cI=\{\varnothing\}$ since $D,T_s\le S$.

\paragraph{Exactly one two-element member $\{j,l\}$.}
Put $\eta=1$ if $\{i\}\in\cI$, and zero otherwise. Then $C=A_i$
for $\eta=0$ and $C=A_i\cap P_i$ for $\eta=1$. By \eqref{eq:caps},
\[
             b-k=a_i+u_i-\eta v_i .
\]
The estimate $\rho(C)\le a_i-\eta v_i$ proves both the first and
third bounds. For the second, \eqref{eq:Ds} gives
$\rho(C\cap D)\le a_i-v_i-k_0\le b-2k$.

\paragraph{At least two two-element members.}
If the only missing pair is $\{j,l\}$, then $C=B_i$ and
$b-2k=t+n_{\{j,l\}}\ge p_i\ge\rho(B_i)$. With all pairs but
without $[3]$ we have $C=T$ and $b-2k=t\ge c$.
With $[3]$ we have $C=0$ and $b-2k=0$. In each case the strongest
of the three bounds suffices.

\paragraph{Preserving the common intersection.}
If $t=c$, only the $c$ unrestricted rows can be nonzero on $T$.
If $t>c$, then $t=t_0$ and $k_0=g=k=0$. Require $t-c$ of the
$t$ unrestricted rows to vanish on $T$, leaving $c$ free. We verify
Rado's inequalities again on the residual space $Y$ for each
basis $X$. For any set of row indices containing a free index,
the sum of the available restriction spaces equals $Y^*$. If the
set includes a newly constrained index but no free index, this sum
contains the restrictions of all forms vanishing on $T$, of dimension
\[
 \dim Y-\dim(Y\cap T_{\overline F})\ \ge\ r-2k-c .
\]
Here $Y\le X_{\overline F}$ and $\dim(X\cap T)\le c$ by independence.
There are only $r-2k-c$ scalar indices other than the free ones.
The remaining index sets retain their original inequalities.
The determinant argument is unchanged. Thus $h_G(T)\le c$ in
both cases, and domination forces equality.

The resulting witness has errors at most $u_i$. Lemma~\ref{lem:lower} forces equality in every coordinate
because $\sum_i u_i=g$. Whenever \eqref{eq:budget} holds one
can choose such a vector with $u_i\le b_i$, completing the proof.
\end{proof}

\section{From one triple to the whole rank table}\label{sec:interval}

Take any interval $[D,E]$ with $\dim(E/D)=2m>0$. Choose an
identification $E/D=W\oplus W$ and let $U_s$ be the inverse
image of $L_s(W)$ in $E$. Let $\Delta(M)$ be the maximum of
zero and the numbers
\begin{equation}\label{eq:interval}
 \rho(D)+\rho(E)+\rho(U_\lambda)
             -\rho(U_0)-\rho(U_\infty)-\rho(U_1)
\end{equation}
over all such intervals, identifications and $\lambda\in\Lambda$.
The list is empty for $q=2$.
When the input triple is fixed, its own associated interval can
overestimate the error (Example~\ref{ex:tilt}). The reduction here
is exact after maximizing over triples.

\begin{theorem}[Uniform budgets]\label{thm:global}
We have $\max_{\mathcal A}g_M(\mathcal A)=\Delta(M)$.
For fixed nonnegative integer budgets $b_i$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item For every ordered triple there exists a witness, allowed
 to depend on the triple, with $\eps_G(A_i)\le b_i$ for each $i$.
 \item $b_1+b_2+b_3\ge\Delta(M)$.
\end{enumerate}
In particular all triples admit exact interpolation if and only if
each expression in \eqref{eq:interval} is nonpositive. The least
common budget on each test is $\lceil\Delta(M)/3\rceil$.
\end{theorem}
\begin{proof}
For $A_1=U_0$, $A_2=U_\infty$, $A_3=U_1$, the space in \eqref{eq:H}
is $U_\lambda$. This follows in the quotient from the diagonal
condition, and the inverse image is full since $D$ lies in all
three spaces. Thus the maximum over triples is at least $\Delta(M)$.

Conversely fix $\mathcal A$ and take its associated $D,E$ from
Section~\ref{sec:hall}. Put $A_i^0=A_i\cap E$ and
$U_{s_i}=A_i^0+D$. Each pair of these $U$'s sums to $E$.
Indeed if $z\in E$ and $z=x_i+x_j$ with $x_i\in A_i$, $x_j\in A_j$,
then $x_i\in E$ because $z,x_j\in P_i$ and $A_i$ is contained
in the other two pair sums. The same holds for $x_j$.
The pair intersections equal $D$ by \eqref{eq:forced} and
$T_{s_i}\cap T_{s_j}=D$. Hence in $E/D$ the three spaces are
pairwise complementary. They have the same dimension, and the
third is the graph of an isomorphism between the first two.
Choose coordinates making it the diagonal.

For each $\lambda\in\Lambda$, $H_\lambda$ is exactly the inverse
image $U_\lambda$ in these coordinates. It contains each $B_i$
by taking $x=0$, $y=0$ or $x+y=0$ in \eqref{eq:H}. The forward
inclusion follows by projection. Conversely lift an axis pair
whose sum is on the diagonal to $x\in A_1^0$, $y\in A_2^0$.
Then $x+y$ differs from an element of $A_3^0$ by an element of $D$.
Write $x+y-z=d_1+d_2$ with $z\in A_3^0$ and $d_i\in A_i\cap D$,
using $D=(A_1\cap D)+(A_2\cap D)$. Replacing $x,y$ by $x-d_1,y-d_2$
puts their sum in $A_3^0$ and preserves $x+\lambda y$ modulo $D$.
Since $D\le H_\lambda$, the entire required coset lies in $H_\lambda$.

Adding $A_1,A_2,A_3$ successively to $E$ and using submodularity gives
\[
      \rho(S)-\rho(E)\le\sum_i\big(\rho(A_i)-\rho(A_i^0)\big).
\]
For $D_i=A_i\cap D$ we have $D_1+D_2=D$,
$(D_1\cap D_2)+D_3=D$ and $\bigcap_iD_i=T$.
Apply submodularity first to $D_1,D_2$, then to $D_1\cap D_2,D_3$.
This gives $\sum_i\rho(D_i)\ge2\rho(D)+\rho(T)$. It follows that
\begin{align*}
 \sum_i\rho(U_{s_i})
 &\le\sum_i\rho(A_i^0)+3\rho(D)-\sum_i\rho(D_i)\\
 &\le\sum_i\rho(A_i)-\rho(S)+\rho(E)+\rho(D)-\rho(T).
\end{align*}
Each signed term in \eqref{eq:g} is therefore at most its
counterpart in \eqref{eq:interval}. If $D=E$, all these spaces
equal $D$ and the latter expression is zero. The remaining
assertions follow from Theorem~\ref{thm:fixed}.
\end{proof}

\begin{corollary}\label{cor:dual}
The value $\Delta$ cannot increase under minors and is invariant
under duality.
\end{corollary}
\begin{proof}
Restriction uses a smaller set of intervals. For contraction by
$Z$, the rank on $X/Z$ is $\rho(X)-\rho(Z)$. Intervals lift and
the constants cancel. For the dual on $V^*$ use
$\rho^*(Y)=\dim Y-r+\rho(Y^\circ)$, with $Y^\circ$ the annihilator.
The dual interval is $[E^\circ,D^\circ]$. In $W^*\oplus W^*$ the
annihilator of a slope $[u:v]$ has slope $[-v:u]$. An invertible
coordinate change restores the labels. The constant terms cancel,
and the three middle dimensions on the negative side sum to the two
endpoint dimensions and one middle dimension on the positive side.
Thus each signed term is preserved. Use duality twice.
\end{proof}

\section{Sharpness and examples}\label{sec:extreme}

\subsection{Prescribing a few subspace ranks}
The minimum formula below also occurs in reconstruction from
cyclic flats \cite{ab}. Here the specified spaces form a sublattice
closed under ordinary sums and intersections, and they need not be
cyclic flats. We give the short argument because the lower bound
on queries depends on the formula even outside this sublattice.

\begin{lemma}\label{lem:envelope}
Let $\mathcal L$ be a sublattice of the subspace lattice containing
$0,V$. Let $w$ be integral, submodular on $\mathcal L$, zero at $0$
and satisfy $0\le w(Y)-w(Z)\le\dim Y-\dim Z$ for $Z\le Y$ in
$\mathcal L$. Then
\begin{equation}\label{eq:envelope}
 \rho(X)=\min_{Z\in\mathcal L}\big(w(Z)+\dim X-\dim(X\cap Z)\big)
\end{equation}
is a $q$-matroid rank agreeing with $w$ on $\mathcal L$.
\end{lemma}
\begin{proof}
Each term is $w(Z)$ plus the dimension of the image of $X$ in
$V/Z$. Its minimum over $Z$ is nonnegative and monotone, and is
at most $\dim X$ by taking $Z=0$. For $X\in\mathcal L$ the term
at $Z=X$ gives $\rho(X)\le w(X)$. Conversely
$w(X)\le w(X\cap Z)+\dim X-\dim(X\cap Z)$ and $w(X\cap Z)\le w(Z)$.
For minimizers $Z,Z'$ at $X,X'$, the sum of $X\cap Z$ and
$X'\cap Z'$ lies in $(X+X')\cap(Z+Z')$. Their intersection is
$(X\cap X')\cap(Z\cap Z')$. Writing $f_Z$ for the term at $Z$, the dimension identity
and submodularity of $w$ therefore give
\[
 f_Z(X)+f_{Z'}(X')\ge f_{Z+Z'}(X+X')+f_{Z\cap Z'}(X\cap X')
               \ge \rho(X+X')+\rho(X\cap X').
\]
\end{proof}

\begin{theorem}[Sharp query count]\label{thm:query}
The input consists of $F,V,r$, three subspaces given by bases
and access to $\rho$ only through queries $X\mapsto\rho(X)$.
The rank axioms are promised. For $q>2$ the worst-case number
of queries for a deterministic algorithm deciding exact
interpolation is $q+3$, even allowing adaptive queries.
The lower bound is attained already for $n=12$ and $r=6$.
For $q=2$ no queries are needed.
\end{theorem}
\begin{proof}
The upper bound is \eqref{eq:g}. For the lower bound take
$D<E<V$ of dimensions $1,11,12$ with $E/D=F^5\oplus F^5$.
Use the lattice of $0,D$, all $q+1$ slope preimages $U_s$, and
$E,V$. Fix the three tests $U_0,U_\infty,U_1$. Give the lattice
the weights
\[
\begin{array}{c|cccccc}
 Z&0&D&U_0,U_\infty,U_1&U_\lambda\ (\lambda\in\Lambda)&E&V\\ \hline
 w(Z)&0&0&3&4&5&6 .
\end{array}
\]
Form $q+3$ alternatives by changing just one entry at one space.
Decrease the weight of any one test by one, or increase by one
the weight of $D$, $E$ or any one extra slope. In each alternative
the increments respect dimensions, and for distinct slopes the
sum of their weights is at least $w(D)+w(E)$. These are all
incomparable pairs. Apply Lemma~\ref{lem:envelope} to each table.
The original triple has defect zero. Every alternative has defect
one, since there is at least one extra slope. Explicitly, the
initial expression at every extra slope is $0+5+4-3\cdot3=0$.
Each change increases one or more of these expressions by one and
leaves the others unchanged.

It remains to exclude a single query off the lattice detecting
several changes. Fix any $X$ and write $f_Z$ for the original
term at $Z$ in \eqref{eq:envelope}. Raising one weight changes the
answer only at a unique minimizer. Lowering one changes it only
at a minimizer, since the terms are integers. Two distinct tests
$U_i,U_j$ cannot both minimize, because
\[
       f_{U_i}+f_{U_j}\ \ge\ f_D+f_E+1 .
\]
Indeed the two intersections with $X$ sum inside $X\cap E$ and
intersect in $X\cap D$, while $3+3=0+5+1$. Thus each query on the
original input distinguishes at most one alternative. With fewer
than $q+3$ queries, some alternative would give exactly the same
answers. Determinism would force the same queries and the same
decision on that alternative, which has the opposite answer.
\end{proof}

\subsection{All possible worst errors}
\begin{theorem}\label{thm:range}
At fixed dimension $n$ and rank $r$, the possible values of $\Delta$
are $\{0\}$ for $q=2$. For $q>2$ they are exactly
\[
           0,1,\ldots,\left\lfloor\frac{\min(r,n-r)}2\right\rfloor .
\]
\end{theorem}
\begin{proof}
On an interval put $r'=\rho(E)-\rho(D)$ and
$a_s=\rho(U_s)-\rho(D)$. Each two distinct slopes have
$a_s+a_{s'}\ge r'$. Hence the three designated ranks sum to at
least $3r'/2$ and the extra rank is at most $r'$. This bounds the
defect by $r'/2\le r/2$. Duality gives $(n-r)/2$ as well.

Suppose $q>2$. For $s\ge1$ take $V=F^{2s}\oplus F^{2s}$ and
give the two axes and the diagonal weight $s$, with endpoint
weights $0,2s$. These five spaces satisfy Lemma~\ref{lem:envelope}.
Every extra slope is disjoint from each designated one and has
rank $2s$ by \eqref{eq:envelope}. The defect of the designated
triple is $s$, attaining the upper bound.

Pulling a rank function back along a surjection increases dimension
at fixed rank. This gives a $q$-matroid since the image of an
intersection lies in the intersection of the images. The original
is a restriction on a section, while witnesses for projected tests
pull back with the same errors. Hence $\Delta$ is unchanged.
Dualizing before and after the operation increases rank and
dimension equally and preserves $\Delta$. Add $n-r-2s$ dimensions
by the first operation and $r-2s$ by the second. The value zero is
attained by an ordinary linear map of rank $r$ over $F$.
\end{proof}

\begin{example}\label{ex:three}
For $q>2$, $s=3$ gives a rank-six example in dimension twelve.
Every triple can be matched within one unit per test. On the
designated triple, if the first two ranks must be exact, the
third must increase from three to six. Both $(1,1,1)$ and
$(0,0,3)$ are attained with all pair sums exact.
\end{example}

\paragraph{How a single pair of rows is replaced.}
For an example using both paired and scalar rows take
$F=\F_4=\{0,1,\omega,\omega^2\}$ and $\dim W=4$.
On $W\oplus W$ assign rank four to the whole
space, rank zero to zero, rank two to the axes and diagonal, and
ranks three and two to $L_\omega$ and $L_{\omega^2}$ respectively.
Lemma~\ref{lem:envelope} applies since the sum of any two slope
weights is at least four. On the axes and diagonal the two signed
expressions are $4+3-6=1$ and $4+2-6=0$. Formula~\eqref{eq:par}
gives $k_0=2$ and $t=p_i=v_i=0$. To realize $(0,0,1)$,
\eqref{eq:list} keeps one pair and adds one row of each type
$\{1,3\}$ and $\{2,3\}$. Their combined capacities are $(2,2,3)$.
Every witness of minimum total error preserves the rank of $L_\omega$ by Lemma~\ref{lem:lower}.

\begin{example}[An interval can overestimate a fixed error]\label{ex:tilt}
Let $q>2$. Take the $s=1$ example on $U$ with designated planes $L_0,L_\infty,L_1$
and rank $\rho_0$. Add a one-dimensional summand $J$ and set
\[
  \rho(X)=\rho_0(X\cap U)+\dim X-\dim(X\cap U)
                  \qquad(X\le U\oplus J).
\]
This is the dual of pulling back the dual rank along projection
to $U^*$. Take $A_1=L_0+J$, $A_2=L_\infty+J$ and $A_3$ the graph
of a nonzero functional $L_1\to J$. Its intersection with $U$
is a line, so its rank is $1+1=2$, as are the first two ranks.
We have $S=U\oplus J$, $T=0$ and $\rho(S)=3$.
Since $\rho(H_\lambda)\le3$, every signed term is at most
$3+0+3-6=0$. Yet the three pair sums are $S$ and the pair
intersections are $J,0,0$. Hence $D=J$, $E=S$ and the three
quotient planes have defect one. Here the associated interval attains the worst defect,
although the original triple admits exact interpolation.
\end{example}

\subsection{The first possible obstruction}
Define the \emph{obstruction depth} of $M$ to be the least number
of subspaces on which no witness is simultaneously exact, with
value infinity when no such family exists.

\begin{corollary}\label{cor:depth}
For $2\le r\le n-2$ the minimum finite obstruction depth among
$q$-matroids of rank $r$ on $F^n$ is four for $q=2$ and three for
$q>2$. For $\min(r,n-r)\le1$ every such matroid
has infinite obstruction depth.
\end{corollary}
\begin{proof}
The lower bounds follow from Theorem~\ref{thm:fixed}.
For $q>2$, use Theorem~\ref{thm:range} with defect one.
For $q=2$ use the four-plane example of Ceria and Jurrius
\cite{cj}. Identify $F^4$ with $\F_4^2$. The four graphs of
multiplication by $\alpha\in\F_4$, together with the vertical
plane, are pairwise disjoint off zero. Assign rank one to four of
them and rank two to the ambient space in \eqref{eq:envelope},
including also zero with rank zero. Every other plane has rank two.

Choose a binary basis $e_1,e_2$ of $\F_4$. In the exterior square
the sum of the four vectors
$(e_1,\alpha e_1)\wedge(e_2,\alpha e_2)$ equals the wedge of a
basis of the vertical plane. The first-coordinate term occurs four
times, the mixed terms vanish since $\sum_\alpha\alpha=0$, and
each of the three nonzero multiplications has binary determinant
one. Thus the five wedges sum to zero. Vanishing of a map's
exterior square on the four chosen wedges forces vanishing on the
fifth, contrary to domination.

For larger dimensions the two operations in the proof of
Theorem~\ref{thm:range} preserve the obstruction. For pullback
restrict a proposed witness to the original section, which still
has full rank by domination. Duality preserves errors at
annihilator tests. Indeed the dual of a represented rank is
represented by restriction of covectors to the kernel of the
representing map, as follows by rank-nullity. Thus the binary
example extends to all claimed ranks and dimensions.

Finally rank zero is represented by the zero map. In rank one
let $L$ be the sum of all rank-zero subspaces. By submodularity
$\rho(L)=0$. Choose $K$ with $[K:F]\ge\dim(V/L)$ and compose
$V\to V/L$ with an $F$-linear injection $V/L\to K$.
Its $K$-linear extension on $V_K$ has image rank zero on $X_K$
exactly when $X\le L$, so it represents $M$. Duality gives the
two remaining boundary ranks.
\end{proof}

\section{Normalized block maps and inequalities on sums}\label{sec:block}

A broader linear model allows rational errors. Take a positive
integer $m$ and an $F$-linear map $P:V\otimes_F F^m\to Z$.
Use the normalized rank
\[
 h_P(X)=\frac{1}{m}\dim_F P(X\otimes_F F^m).
\]
Require $h_P(V)=r$ and $h_P\ge\rho$. This is the tensor description
of a matrix representation, as in \cite[Proposition~3.2]{ad}.
In coordinates, the rows of $P$ are bilinear forms on $V\times F^m$.
The dimension of their span after restriction to $X\times F^m$
is the rank of the restricted matrix, which gives the displayed
formula after division by $m$. A witness over a
degree-$m$ extension gives such a map by restriction of scalars.
The block size below is allowed to vary.

\begin{proposition}\label{prop:block}
For nonnegative rational budgets, the criterion for these maps on
a fixed triple remains \eqref{eq:budget}. The uniform criterion
remains $b_1+b_2+b_3\ge\Delta(M)$. In particular the minimum
uniform common budget is $\Delta(M)/3$.
\end{proposition}
\begin{proof}
In a basis of $F^m$ the three input subspaces become $m$ copies
of the originals. Sums, intersections and the relation
\eqref{eq:H} are computed componentwise. Apply Lemma~\ref{lem:lower}
to the enlarged triple and divide by $m$.

Conversely choose rational $u_i\in[0,b_i]$ summing to $g=g_M(\mathcal A)$.
For $g=0$ use exact interpolation. For $g>0$ take the three witnesses
putting all $g$ units on one respective test, over the same finite
extension. Restrict scalars and take a direct sum with integer copy
counts in proportions $u_i/g$. Its normalized errors are exactly
$u_i$. Maximizing over triples proves the uniform statement.
\end{proof}

\paragraph{What can inequalities on sums detect?}
A homogeneous $F$-linear rank inequality is a real linear inequality
with zero constant term in the numbers
$\dim_F(\sum_{i\in I}W_i)$, valid for every family of subspaces
in every finite-dimensional $F$-space.
For any normalized block map the numbers $h_P(\sum_{i\in I}X_i)$
satisfy every such inequality \cite[Theorem~18]{din}.
Indeed the images of $X_i\otimes F^m$ sum to the image of
$(\sum_i X_i)\otimes F^m$, and division by $m$ preserves the inequality. The scalar relation \eqref{eq:H}
detects a constraint that all such tests together can miss.

\begin{proposition}\label{prop:sep}
For $q>2$ there is a rank-two $q$-matroid satisfying every
homogeneous $F$-linear rank inequality evaluated on sums of any
finite family of subspaces, yet failing exact interpolation on
three tests even by normalized block maps.
\end{proposition}
\begin{proof}
Use the $s=1$ construction in Theorem~\ref{thm:range}.
It has positive defect. To check the inequalities, consider
the projective points of the ground space as in \cite{jany}.
Partition them into the points of each of the three designated
planes and singleton classes elsewhere. A nonzero subspace has
rank one precisely when all its points lie in one class.

Take a finite extension $K$ large enough to assign distinct lines
of $K^2$ to distinct classes. For $X\le V$ let $W_X$ be the
$K$-span of the lines assigned to its points. For any family
$(X_i)$ and index set $I$ we have
\[
 \dim_K\sum_{i\in I} W_{X_i}=\rho\left(\sum_{i\in I} X_i\right).
\]
Both sides vanish for a zero sum. They equal one exactly when all
nonzero inputs are contained in the same designated plane or in
the same singleton point, and equal two otherwise. Restriction
of scalars multiplies all these dimensions by the same degree.
Homogeneity proves every stated inequality.
\end{proof}

The assignment $X\mapsto W_X$ in this proof preserves the required
dimensions of sums. It need not be induced by one map on a tensor
product. That additional constraint is used in Proposition~\ref{prop:block}.

\section{Finite checks and scope}

The query bound assumes a valid $q$-matroid rank oracle. It does
not include the cost of checking the rank axioms. For a single
test triple all the subspaces in \eqref{eq:g} are computed over
$F$. The extension in Theorem~\ref{thm:fixed} is used to realize
the bound. Its stated size is sufficient and need not be minimal.

The source contains a Python verification script. With the file
saved as \texttt{paper.tex}, use Python 3.10 or later with
assertions enabled and run
\begin{verbatim}
sed -n 's/^%Q12 //p' paper.tex > verify.py
python3 verify.py
\end{verbatim}
For the paired projection the script enumerates $X\le F^m\oplus F^m$
and all row counts $0\le k\le m$. It computes the best rank by
enumerating kernels of codimension $k$, independently of the formula.
It suffices to use full-rank matrices $P$ since any row space of
dimension below $k$ can be enlarged. The last two columns below restrict to $1\le k\le\dim(X)/2$.
\begin{center}
\begin{tabular}{crrr}
\toprule
$(q,m)$ & All pairs $(X,k)$ & Rank $2k$ attained & Rank $2k$ impossible\\
\midrule
$(2,3)$ & 11,300 & 3,432 & 45\\
$(3,3)$ & 226,528 & 67,536 & 108\\
$(2,4)$ & 2,085,995 & 735,332 & 1,656\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Row counts and slopes.}
For fixed triples we compare \eqref{eq:g} with enumeration of row
multiplicities and the twenty downsets in \eqref{eq:rows}. The
111,451 test cases include repeated triples under different budgets,
and examples in dimensions four and five. A separate calculation
over $\F_4$ uses the five planes $L_s(\F_4^2)$, each assigned
rank one or two with ambient rank two. For all 32 assignments
and all 60 ordered triples of distinct planes, \eqref{eq:H} gives the two remaining planes. Either additional
slope can be the unique one forcing a positive error, and they can tie.

\paragraph{Direct search for maps.}
For the two rank-two examples in dimension four we also evaluate
image ranks directly, independently of the row criterion. The table
counts normalized candidates, the maps among them dominating the
target, and unordered triples with repetition in the entire ground
lattice. The last column counts triples with positive defect.
\begin{center}
\begin{tabular}{crrrr}
\toprule
$(q,|K|)$ & Candidates & Dominating & Triples & Positive\\
\midrule
$(2,8)$  & 4,745 & 24 & 52,394 & 0\\
$(3,81)$ & 18,252 & 12,960 & 1,610,564 & 1\\
\bottomrule
\end{tabular}
\end{center}
For $\F_8$ we enumerate all rank-two row spaces.
For $\F_{81}$ the search is restricted to maps keeping at least
two of the three designated planes at rank one. Fixing a pair,
normalize the first basis vector of each plane to map to the
corresponding output coordinate vector. The second vector maps
to a multiple with scalar in $K\setminus F$ by domination on
ground lines. This gives $3(81-3)^2$ candidates counting the chosen pair
as part of the data. Only rejected candidates can occur for more
than one pair, by Lemma~\ref{lem:lower}.

For every triple in each example, the resulting tables realize
every minimum-total allocation with equality on the three pair
sums, $S$ and $T$. These tests overlap the row-count checks.
They supplement the proofs and give no general bound on the
smallest extension degree.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}